\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\numberwithin{equation}{section}
\title{Euler's constant through harmonic blocks, positive integrals and prime-power residues}
\author{Mohijit Singh}\date{7 December 2026}
\hypersetup{pdfauthor={Mohijit Singh},pdftitle={Euler's constant through harmonic blocks, positive integrals and prime-power residues}}
\begin{document}
\maketitle
\begin{abstract}
We study three arithmetic settings for Euler's constant: integer combinations of harmonic numbers on a block, positive log-free polynomial integrals, and Bernoulli floor sums at prime powers. For the block entries $X_j=2jH_j-jH_{j^2-1}-1$, one congruence determines every attainable integral pair $(\sum c_jX_j,\sum jc_j)$. Every integer second coordinate occurs for $m\ge20000$, although the coefficient lattice imposing integrality has logarithmic index $(4+o(1))m^2$. Two nested reciprocal-square interpolants on the same block give strictly upper rational approximations with exponential decay for $m\ge97$. Their prescribed coefficients have superexponential common denominator, and direct denominator clearing makes the error diverge. For polynomial integrals we give the exact index of denominator cancellation; for the floor sums we give a necessary and sufficient residue criterion and a sharp distance scale. These results isolate different obstructions to a vanishing positive integer linear form. Irrationality remains unresolved.
\end{abstract}
\section{Introduction}
Write $H_n=\sum_{r=1}^n r^{-1}$ and $\gamma=\lim_{n\to\infty}(H_n-\log n)$. Consider the assertion
\begin{equation}\label{target}
\forall k\in\mathbb Z_{\ge1}\quad\exists m\ge\max(2,k),\quad
c_m,\ldots,c_{2m}\in\mathbb Z:\quad A\in\mathbb Z,\quad B\ge k,\quad 0<A-B\gamma<1/k,
\end{equation}
where $m$ is integral and
\begin{equation}\label{forms}
 X_j=2jH_j-jH_{j^2-1}-1,\qquad A=\sum_{j=m}^{2m}c_jX_j,\qquad B=\sum_{j=m}^{2m}jc_j .
\end{equation}
Writing $X_j/j=2H_j-H_{j^2}+j^{-2}-j^{-1}$ exhibits the cancellation $2\log j-\log(j^2)=0$. The difficulty in \eqref{target} is the size and sign of the error \emph{after} the rational part becomes integral. We determine the arithmetic image exactly and exhibit a family for which the analytic and arithmetic costs can both be bounded. We do not resolve \eqref{target}.

\section{Contributions and relation to earlier work}
The single-site estimate has a direct antecedent. S\^{\i}nt\u{a}m\u{a}rian~\cite{sint} bounded $2H_j-H_{j^2}-\gamma$ with best constants. Our slope differs from that expression before subtraction of $\gamma$ by the explicit correction $j^{-2}-j^{-1}$. Bado~\cite{bado} studied cancellation of logarithms and inverse-power moments in harmonic linear forms and analysed a denominator obstruction on powers of two. Thus neither harmonic extrapolation nor the observation that a denominator can overwhelm its error constitutes the contribution here.

\paragraph{What the block construction adds.}
Theorems~\ref{thm:ha-upper} and~\ref{thm:ha-LCD} concern the \emph{same} explicit vector. On $m,\ldots,2m$ two interpolants at the nodes $j^{-2}$ give a mass-one combination with strictly positive error for every $m\ge97$. The error is exponentially small but bounded below by $1/[8(m-1)1536^m]$. For every fixed prime, factorial valuations force a contribution to the coefficient denominator. Taken together they imply $\log D_m/m\to\infty$. Consequently direct scaling makes the error diverge. A denominator estimate alone would not establish that conclusion. Equation~\eqref{eq:minimal-scalar-scaling} measures the potentially different cost of representing the same slope with other weights. Bounding that cost is open. Independently, Theorem~\ref{thm:binomial-prime-poles} identifies an entire interval of primes surviving in the \emph{reduced scalar denominator} of a different, binomial family.

\paragraph{Provenance of the arithmetic results.}
The prime-power crossing argument for prescribed $B$ predates the nested interpolation construction in this project. Theorem~\ref{thm:integrality-prescribed-B} gives it with an explicit sufficient threshold and a weight bound. The single congruence of Theorem~\ref{image} computes the full image, including the possible values of $A$ at fixed $B$. Its proof uses elementary integer lattice algebra. Once finite index is known, Corollary~\ref{equiv} follows from irrational rotation. Its role is to establish the exact logical strength of the question. These contributions are stated for the specified families without a claim of literature-wide priority.

\section{Slopes and positive differences}
Put $R_j=X_j/j$ and $T_j=(j+1)X_j-jX_{j+1}$. The definition of $\gamma$ gives $R_j\to\gamma$. With $u=j(j+1)$, direct subtraction gives
\begin{equation}\label{det}
T_j=u\sum_{n=j^2}^{(j+1)^2-1}\frac1n-(2j+1)
=\sum_{s=1}^j\frac{2s^2}{u^2-s^2}>0 .
\end{equation}
Indeed the summation indices run from $u-j$ to $u+j$, so the terms at $u\pm s$ pair. Consequently $R_j$ decreases strictly to $\gamma$. Telescoping $R_n-R_{n+1}=T_n/[n(n+1)]$ gives the signed identity
\begin{equation}
 A-B\gamma=\sum_{n=m}^{2m-1}\left(\sum_{j=m}^n jc_j\right)\frac{T_n}{n(n+1)}
 +B(R_{2m}-\gamma).
\end{equation}
Although the kernel is positive, its partial-sum coefficients can have either sign.

\section{The integral image}
Let $L_m$ consist of all integral pairs in \eqref{forms} arising from integer block weights. Choose a positive common denominator $D$ of the $X_j$ in the block. Define
\[
 x_j=DX_j,\quad z=x_{m+1}-x_m,\quad h=\gcd_j(x_j-jz),\quad g=\gcd(D,h).
\]
Here gcds are nonnegative. In particular $x_m-mz=DT_m>0$.

\begin{theorem}\label{image}
For every $m\ge2$ the lattice $L_m$ has rank two and satisfies
\begin{equation}\label{cong}
 (A,B)\in L_m\quad\Longleftrightarrow\quad (A,B)\in\mathbb Z^2,\qquad h\mid DA-zB .
\end{equation}
Put $d=h/g$ and $b_0=g/\gcd(g,z)$. A basis is $(d,0),(r,b_0)$, where $(D/g)r\equiv zb_0/g\pmod d$. The index is $d b_0$.
\end{theorem}
\begin{proof}
Write $e_j$ for the coordinate vectors and $v=e_{m+1}-e_m$. The raw map $c\mapsto (DA,B)$ sends $v$ to $(z,1)$. The vectors $e_j-jv$ generate the kernel of the second coordinate since $c-Bv=\sum_j c_j(e_j-jv)$. Their first coordinates generate $h\mathbb Z$. Thus the raw image is precisely $(zB+ht,B)$ with $B,t\in\mathbb Z$. Requiring the first coordinate to belong to $D\mathbb Z$ gives \eqref{cong}. The congruence is soluble in $A$ exactly when $g\mid zB$, or $b_0\mid B$. After division by $g$, the coefficient of $A$ is invertible modulo $d$, giving the asserted basis and index.
\end{proof}

\begin{corollary}\label{equiv}
Assertion \eqref{target} holds if and only if $\gamma$ is irrational. In the reverse implication one may prescribe $m=\max(2,k)$.
\end{corollary}
\begin{proof}
If $\gamma=a/b$ with $a\in\mathbb Z$, $b\in\mathbb Z_{>0}$, then $b(A-B\gamma)$ is integral. A positive form is at least $1/b$, contradicting \eqref{target} at $k=b$.

Conversely, assume $\gamma$ irrational. Fix $k$ and $m=\max(2,k)$. Let $N=[\mathbb Z^2:L_m]$. Lagrange's theorem gives $N\mathbb Z^2\subseteq L_m$. The fractional parts of arbitrarily late positive multiples of an irrational number meet every open subinterval of $(0,1)$. Indeed, subdividing $[0,1)$ into $Q$ equal intervals and comparing $Q+1$ multiples gives a positive step $s$ with $0<\delta=\|s\gamma\|<1/Q$. From any starting index the next $\lfloor1/\delta\rfloor$ steps of size $s$, together with the starting point, form a translated circular mesh of maximum gap $\delta$. Taking $Q$ large proves the claim. Choose $q$ with $Nq\ge k$ and $0<\lceil q\gamma\rceil-q\gamma<1/(kN)$. Then $(N\lceil q\gamma\rceil,Nq)\in L_m$ has the required error. The irrationality assumption is used only for this implication.
\end{proof}

\subsection{Index in the space of weights}
The index of $L_m$ measures missing \emph{pairs}. A different index measures how frequently an arbitrary integer vector has an integral rational part. Set $\Lambda_m=\{c\in\mathbb Z^{m+1}:\sum c_jX_j\in\mathbb Z\}$.
\begin{proposition}
As $m\to\infty$, $\log[\mathbb Z^{m+1}:\Lambda_m]=(4+o(1))m^2$.
\end{proposition}
\begin{proof}
The image of $c\mapsto\sum c_jX_j\bmod1$ is cyclic of order equal to the least common denominator of all $X_j$. This order divides $\operatorname{lcm}(1,\ldots,4m^2-1)$. For each prime $4m-1\le p<4m^2$, set $t_j=\lfloor(j^2-1)/p\rfloor$. Multiplying by $p$ leaves $pX_j\equiv-jH_{t_j}\pmod p$, since $p>2m$ and $p^2>4m^2$. Here $H_0=0$. The sequence $t_j$ increases by steps of at most one. It takes at least two values: if $p>m^2-1$ the first value is zero and the last positive, while otherwise the range of square cutoffs has length $3m^2>p$. Two successive distinct harmonic sums differ by a unit modulo $p$, since $t_{2m}<p$. At least one $X_j$ therefore has denominator divisible by $p$. The prime number theorem applied to this product of primes and to the lcm upper bound gives the assertion.
\end{proof}
This large index concerns the whole coefficient lattice. It gives no individual lower bound for every nonzero weight vector.

\section{Exact integrality with a prescribed coefficient}
\label{sec:integrality}

For a rational number $q$, let $\operatorname{den}(q)$ denote its positive
reduced denominator. For a prime $p$, a rational number is called
$p$-integral if its reduced denominator is prime to $p$; a $p$-adic unit
is a rational number whose numerator and denominator are both prime to
$p$. Congruences modulo $p$ between $p$-integral rationals have their usual
meaning after inverting denominators modulo $p$.

\begin{lemma}[Local pairs]
\label{lem:local-pairs}
Let $m\ge20000$, put $L=\lfloor3m/2\rfloor$, and let $p\le L^2$ be a
prime. If $P=p^e$ is the largest power of $p$ not exceeding $L^2$, there
exist integers $m\le i<k\le2m$ such that
\[
 k-i\le3,\qquad p\nmid ik,\qquad
 PR_i,PR_k\text{ are }p\text{-integral},\qquad
 P(R_i-R_k)\text{ is a }p\text{-adic unit}.
\]
In particular, for $T_{ik}=kX_i-iX_k$, one has $v_p(T_{ik})=-e$.
\end{lemma}

\begin{proof}
Maximality gives $pP>L^2$. We distinguish two cases.

Suppose first that $P>40m$. The inequalities
\[
 L^2\ge2(m+4)^2,\qquad L+2\le2m
\]
hold for $m\ge20000$. There is a multiple $hP$ in
$[(m+4)^2,L^2]$: if $P\ge(m+4)^2$, take $h=1$; otherwise take the first
multiple at least $(m+4)^2$, which is less than $2(m+4)^2$.
As $hP\le L^2<pP$, we have $1\le h<p$.
Put $s=\lfloor\sqrt{hP}\rfloor$. Choose an integer $i$ prime to $p$
among $s-1,s$, and an integer $k$ prime to $p$ among $s+1,s+2$.
These choices exist because consecutive integers cannot both be divisible
by $p$. They lie in $[m,2m]$, satisfy $k-i\le3$, and obey
\[
 i^2-1<hP\le k^2-1,\qquad
 k^2-i^2\le12m<P.
\]
It follows that
\[
 \left\lfloor\frac{i^2-1}{P}\right\rfloor=h-1,
 \qquad
 \left\lfloor\frac{k^2-1}{P}\right\rfloor=h,
 \qquad k^2-1<(h+1)P\le pP.
\]
The last bound remains valid even when $k>L$.
In
\[
 PR_j=P\left(2H_j-H_{j^2-1}-\frac1j\right),\qquad j\in\{i,k\},
\]
all terms vanish modulo $p$ except those coming from multiples of $P$
in the longer harmonic sum. Indeed $j<P$, and all long-sum denominators
are less than $pP$ and therefore have $p$-adic valuation at most $e$.
Thus the displayed quantities are $p$-integral and
\[
 PR_i\equiv-H_{h-1}\pmod p,\qquad
 PR_k\equiv-H_h\pmod p.
\]
Their difference is congruent to $1/h$, a unit modulo $p$.

Now suppose that $P\le40m$. Since $L\ge3m/2-1$,
\[
 p>\frac{L^2}{40m}>\frac m{20},\qquad
 p^2>\frac{m^2}{400}>40m.
\]
If $p\le L$, then $p^2\le L^2$, contradicting $P\le40m$.
Consequently $L<p$, $P=p$, and $p\le40m$.
For each integer $m\le j\le\lfloor5m/4\rfloor$, consider the integer
interval
\[
 I_j=[j^2,(j+1)^2-1].
\]
Its cardinality $\ell_j=2j+1$ satisfies
\[
 \frac p{25}\le\ell_j\le\left(2-\frac1{25}\right)p.
\]
For the lower bound, use $\ell_j\ge2m$ and $p\le40m$; for the upper
bound, use $\ell_j\le5m/2+1$ and $p>3m/2-1$.
Also $j+1<p$ throughout this range.

Partition these consecutive indices into the run with $\ell_j\le p$
and the run with $\ell_j>p$. At least one run has length $T>m/8$, so
$T/25>1$. If that run has $\ell_j\le p$, each of its intervals contains
at most one multiple of $p$, whereas their contiguous union has more
than $p$ integers and therefore contains a multiple. If instead the run
has $\ell_j>p$, each interval contains at least one multiple, whereas
their union contains at most
\[
 \left(2-\frac1{25}\right)T+1<2T
\]
multiples. In either case some $I_j$ contains exactly one multiple $hp$.
Since $(j+1)^2-1<p^2$, this multiple has $1\le h<p$.
Take $i=j$ and $k=j+1$. Their short harmonic sums have indices below $p$,
and their long harmonic sums have cutoffs below $p^2$. Reduction modulo
$p$ therefore gives
\[
 p(R_i-R_k)\equiv\frac1h\pmod p.
\]
This proves the desired claims in the second case as well.
Finally, $T_{ik}=ik(R_i-R_k)$ and $p\nmid ik$, so its valuation is $-e$.
\end{proof}

\begin{theorem}[Integrality with arbitrary prescribed $B$]
\label{thm:integrality-prescribed-B}
For every integer $m\ge20000$ and every $b\in\mathbb Z$, there exist
integers $c_m,\ldots,c_{2m}$ such that
\[
 \sum_{j=m}^{2m}jc_j=b,\qquad
 \sum_{j=m}^{2m}c_jX_j\in\mathbb Z.
\]
Moreover, the coefficients can be chosen to satisfy
\[
 \sum_{j=m}^{2m}j|c_j|
 \le (2m+1)|b|+32m^4(4m^2)^{12m+5}.
\]
In particular, the second term is $\exp(O(m\log m))$, with an absolute
implied constant independent of $b$.
\end{theorem}

\begin{proof}
Start with coefficients $-b,b$ at $m,m+1$ and zero elsewhere.
Their $B$-coordinate is $b$, their rational coordinate is $bz$, where
$z=X_{m+1}-X_m$, and their weighted absolute sum is $(2m+1)|b|$.
The denominator of $z$ divides
$\operatorname{lcm}(1,\ldots,(m+1)^2-1)$.
Thus every prime $p$ dividing it is at most $(m+1)^2-1<L^2$, and its
exponent in that denominator is no greater than the exponent $e$ for
which $p^e$ is the largest power not exceeding $L^2$.

For each such prime, choose the pair $i,k$ from
Lemma~\ref{lem:local-pairs}, and put
\[
 T=T_{ik}=kX_i-iX_k,\qquad D=\operatorname{den}(T).
\]
The coefficient vector having entries $k,-i$ at $i,k$ has $B=0$ and
rational coordinate $T$. Since $v_p(T)=-e$, we have $p^e\mid D$ and
\[
 \frac{D}{p^e}T=\frac{u}{p^e}
 \quad\text{for an integer }u\text{ prime to }p.
\]
In the group $\mathbb Q/\mathbb Z$, every rational class is the sum of
its components of prime-power order. The $p$-component of $bz$ has
order dividing $p^e$. Since $u/p^e$ generates the subgroup of order
$p^e$, there exists an integer $a_p$ with $0\le a_p<p^e$ such that
adding
\[
 a_p\frac{D}{p^e}T
\]
cancels that component. This correction has no component at any other
prime. It is realized by an integer coefficient vector, preserves $B$,
and has multiplier $a_pD/p^e<D$. Applying these corrections at all
primes dividing $\operatorname{den}(z)$ makes the rational coordinate
an integer and leaves $B=b$.

It remains to bound the size of the corrections. Since $k-i\le3$,
\[
 R_i-R_k
 =-2\sum_{r=i+1}^{k}\frac1r
   +\sum_{r=i^2}^{k^2-1}\frac1r-\frac1i+\frac1k.
\]
This expression has at most $12m+5$ reciprocal terms, counted with
multiplicity but with the coefficient $-2$ kept as an integer
coefficient. Each denominator is at most $4m^2$. The denominator of
$T=ik(R_i-R_k)$ divides a product of these denominators, so
\[
 D\le(4m^2)^{12m+5}.
\]
The vector with entries $k,-i$ has weighted absolute sum
$2ik\le8m^2$. There are fewer than $4m^2$ primes to correct. The triangle
inequality therefore bounds the total added weighted absolute sum by
$32m^4(4m^2)^{12m+5}$, proving the assertion.
\end{proof}

Theorem~\ref{thm:integrality-prescribed-B} controls exact integrality and
the coefficient of $\gamma$. It supplies no estimate tending to zero
for the signed error $\sum_j c_j(X_j-j\gamma)$; its coefficient bound
alone does not imply such an estimate.
\section{Nested interpolation: analytic cancellation and its arithmetic cost}
\label{sec:harmonic-analytic}

We construct rational coefficient vectors on the required block with
coefficient of $\gamma$ equal to one and strictly positive, exponentially
small error.  We then prove that clearing the denominators of these
particular vectors destroys their smallness.  This last assertion concerns
common scaling of the specified vectors; it does not constrain other
representations of their scalar values.

\subsection{The analytic identity}

For positive integers $n$, put
\[
 e_n=\log n+\gamma+\frac1{2n}-H_n.
\]
The harmonic-number form of Binet's remainder identity (cf.~\cite{DLMF}) is
\begin{equation}\label{eq:ha-binet}
 e_n=2\int_0^\infty
 \frac{t\,dt}{(n^2+t^2)(e^{2\pi t}-1)}.
\end{equation}
For clarity, this identity can also be obtained from elementary Laplace
transforms.  The function
\[
 f(x)=\frac1{e^x-1}-\frac1x+\frac12
\]
has the partial-fraction representation
\[
 f(x)=2\sum_{\ell=1}^\infty\frac{x}{x^2+4\pi^2\ell^2}
     =2\int_0^\infty\frac{\sin(tx)}{e^{2\pi t}-1}\,dt.
\]
The first equality is the standard partial-fraction expansion (\href{https://dlmf.nist.gov/4.36.E3}{DLMF 4.36.3}) of
$\tfrac12\coth(x/2)-1/x$; the second follows by expanding the denominator
as a geometric series and integrating the exponential terms.
Writing $I_n=\int_0^\infty e^{-nx}f(x)\,dx$, direct integration gives
\[
 I_n-I_{n+1}
 =\frac1{2n}+\frac1{2(n+1)}-\log(1+1/n)
 =e_n-e_{n+1}.
\]
Both sequences tend to zero, so $I_n=e_n$.  Substituting the sine
representation and using
$\int_0^\infty e^{-nx}\sin(tx)\,dx=t/(n^2+t^2)$ proves
\eqref{eq:ha-binet}.  The interchange is justified absolutely:
$|\sin(tx)|\le tx$ near $t=0$, and the factor
$(e^{2\pi t}-1)^{-1}$ decays exponentially at infinity.
Finally, subtraction in the definition of $R_j$ gives
\begin{equation}\label{eq:ha-R}
 R_j-\gamma=\frac1{2j^2}-2e_j+e_{j^2}.
\end{equation}

\begin{lemma}[Reciprocal-node interpolation]\label{lem:ha-interp}
Let $J$ be a set of $s+1$ distinct positive integers, with $s\ge1$.
For $j\in J$ define
\[
 x_j=j^{-2},\qquad
 w_j=\prod_{\substack{\ell\in J\\\ell\ne j}}
       \frac{x_\ell}{x_\ell-x_j},\qquad
 c_j=\frac{w_j}{j},\qquad P_J=\prod_{j\in J}x_j.
\]
Then $\sum_{j\in J}jc_j=1$,
$\sum_{j\in J}w_jx_j^r=0$ for $1\le r\le s$, and
\begin{equation}\label{eq:ha-rational}
 \sum_{j\in J}\frac{w_jx_j}{1+ax_j}
 =\frac{a^sP_J}{\prod_{j\in J}(1+ax_j)}
\end{equation}
for every complex $a$ away from the poles.
\end{lemma}
\begin{proof}
The weights $w_j$ are the values at zero of the Lagrange basis
polynomials for the nodes $x_j$, which proves the moment identities.
To verify \eqref{eq:ha-rational}, multiply by
$\prod_{j\in J}(1+ax_j)$.  The resulting polynomial has degree at most
$s$.  Its coefficients of degrees $0,\ldots,s-1$ vanish by the
moment identities.  Its coefficient of degree $s$ is
$P_J\sum_jw_j=P_J$.
\end{proof}

\begin{lemma}[Signed integral decomposition]\label{lem:ha-FG}
With the notation of Lemma~\ref{lem:ha-interp}, set
$\mathcal R_J=\sum_{j\in J}c_jX_j$.  Then
\[
 \mathcal R_J-\gamma=-F_J+G_J,
\]
where
\begin{align}
 F_J&=4P_J\int_0^\infty
 \frac{t^{2s+1}\,dt}
 {(e^{2\pi t}-1)\prod_{j\in J}(1+t^2x_j)}>0,\label{eq:ha-F}\\
 G_J&=2\int_0^\infty\frac{t}{e^{2\pi t}-1}
       \sum_{j\in J}\frac{w_jx_j^2}{1+t^2x_j^2}\,dt.\label{eq:ha-G}
\end{align}
In particular,
\begin{equation}\label{eq:ha-U}
 |G_J|\le \frac{2P_Js!\zeta(s+1)}{(2\pi)^{s+1}}
 \le U_J:=\frac{4P_Js!}{(2\pi)^{s+1}}.
\end{equation}
If every $j\in J$ is at least $s$, then
\begin{equation}\label{eq:ha-F-lower}
 F_J>
 \frac{4P_J}{2\pi}
 \left(\frac{s}{2\pi}\right)^{2s+1}
 \frac{e^{-(s+1)}}{2^{s+1}},
 \qquad
 \frac{F_J}{U_J}>
 \left(\frac{s}{4\pi e}\right)^{s+1}.
\end{equation}
\end{lemma}
\begin{proof}
Insert \eqref{eq:ha-binet} into \eqref{eq:ha-R}, sum with
weights $w_j$, and apply \eqref{eq:ha-rational} with $a=t^2$.
The term $\frac12\sum_jw_jx_j$ is zero.
For the second integral, use
\[
 \frac{x^2}{1+t^2x^2}
 =\frac1{2it}\left(\frac{x}{1-itx}-\frac{x}{1+itx}\right).
\]
Equation~\eqref{eq:ha-rational} and
$|\prod_j(1\pm itx_j)|\ge1$ imply
\[
 \left|\sum_j\frac{w_jx_j^2}{1+t^2x_j^2}\right|
 \le P_Jt^{s-1}.
\]
The identity
\[
 \int_0^\infty\frac{t^a}{e^{2\pi t}-1}\,dt
 =\frac{a!\zeta(a+1)}{(2\pi)^{a+1}}\qquad(a\ge1)
\]
follows by the nonnegative geometric-series expansion.
Together with $\zeta(s+1)\le2$ it proves \eqref{eq:ha-U}.

For the lower bound restrict \eqref{eq:ha-F} to
$[s/(2\pi),(s+1)/(2\pi)]$.
If $j\ge s\ge1$, then $t^2x_j\le1/\pi^2<1$ there;
thus the product in its denominator is at most $2^{s+1}$.
Also $(e^{2\pi t}-1)^{-1}>e^{-(s+1)}$.
This proves the first inequality in \eqref{eq:ha-F-lower}.
Divide by $U_J$ and use $s!\le s^s$ to obtain the second.
\end{proof}

\subsection{A strictly upper rational approximation}

\begin{theorem}[Nested upper extrapolation]\label{thm:ha-upper}
Let $m\ge97$ and set
\[
 J_0=\{m,\ldots,2m-1\},\qquad J_1=\{m,\ldots,2m\}.
\]
Use the preceding interpolation construction on $J_i$ to define
$c^{(i)}$, extending $c^{(0)}_{2m}=0$, and put
\[
 d_j=2c^{(1)}_j-c^{(0)}_j,\qquad
 \mathcal A_m=\sum_{j=m}^{2m}d_jX_j,\qquad
 \varepsilon_m=\mathcal A_m-\gamma.
\]
These rational coefficients satisfy
\[
 \sum_{j=m}^{2m}jd_j=1,\qquad
 0<\varepsilon_m
 \le \exp\!\left(-2(1+\log\pi)m+O(\log m)\right),
\]
and the explicit lower bound
\begin{equation}\label{eq:ha-epsilon-lower}
 \varepsilon_m>\frac1{8(m-1)1536^m}.
\end{equation}
\end{theorem}
\begin{proof}
Write $F_i,G_i$ for the quantities belonging to $J_i$, and put
$\delta_i=\gamma-\mathcal R_{J_i}=F_i-G_i$.
The corresponding orders are $s=m-1$ and $s=m$.
Since $s\ge96$ and $4\pi e<48$, \eqref{eq:ha-F-lower} gives
$|G_i|<F_i/4$, and therefore
\begin{equation}\label{eq:ha-delta-bounds}
 \frac34F_i<\delta_i<\frac54F_i.
\end{equation}

Let $\nu$ be the probability measure proportional to
$t^{2m-1}(e^{2\pi t}-1)^{-1}\,dt$, and set
$h(t)=\prod_{j\in J_0}(1+t^2x_j)^{-1}$.
Dividing the two integrals in \eqref{eq:ha-F} shows that
\[
 \frac{F_1}{F_0}
 \le x_{2m}\frac{\int t^2h(t)\,d\nu(t)}{\int h(t)\,d\nu(t)}
 \le x_{2m}\int t^2\,d\nu(t).
\]
The second inequality follows from the decreasing character of $h$:
integrating $(t^2-u^2)(h(t)-h(u))\le0$ against
$d\nu(t)d\nu(u)$ gives the required covariance inequality.
Evaluation of the moments now gives
\[
 \frac{F_1}{F_0}
 \le\frac1{4m^2}
 \frac{(2m)(2m+1)}{(2\pi)^2}
 \frac{\zeta(2m+2)}{\zeta(2m)}
 <\frac1{24}.
\]
Indeed the zeta ratio is less than one, and
$(1+1/(2m))/(4\pi^2)<1/24$ because $\pi>3$.
It follows from \eqref{eq:ha-delta-bounds} that
$\delta_1/\delta_0<5/72$.  Thus
\[
 \varepsilon_m=\delta_0-2\delta_1
 >\frac{31}{36}\delta_0>\frac{31}{48}F_0>\frac12F_0>0.
\]
The coefficient identity follows from the interpolation identities.

For an explicit upper bound put $P_0=\prod_{j=m}^{2m-1}j^{-2}$.
Dropping the product denominator in $F_0$ gives
\[
 0<\varepsilon_m<\delta_0\le F_0+|G_0|
 \le
 \frac{8P_0(2m-1)!}{(2\pi)^{2m}}
 +\frac{4P_0(m-1)!}{(2\pi)^m}.
\]
Use $P_0\le m^{-2m}$ and Stirling's formula to obtain the stated
exponential upper bound.  This use of Stirling involves no changing
implicit constants.

For the lower bound use \eqref{eq:ha-F-lower} with $s=m-1$ and
$P_0\ge(2m)^{-2m}$.  Simplification gives
\[
 F_0>
 \frac4{m-1}\left(1-\frac1m\right)^{2m}
 (32\pi^2e)^{-m}
 \ge \frac1{4(m-1)}(32\pi^2e)^{-m}.
\]
Here $(1-1/m)^{2m}\ge1/16$ for $m\ge2$:
the function $x\log(1-1/x)$ is increasing for $x>1$, since its
derivative is $y-\log(1+y)>0$ with $y=1/(x-1)$.
Finally $\varepsilon_m>F_0/2$ and $32\pi^2e<1536$ give
\eqref{eq:ha-epsilon-lower}.
\end{proof}

\subsection{The denominator obstruction for common scaling}

\begin{theorem}[Coefficient denominator growth]\label{thm:ha-LCD}
Let $D_m$ be the least positive integer such that
$D_md_j\in\mathbb Z$ for every coefficient of
Theorem~\ref{thm:ha-upper}.  Then
\[
 \frac{\log D_m}{m}\longrightarrow+\infty,
 \qquad D_m\varepsilon_m\longrightarrow+\infty.
\]
Consequently, if $q_m>0$ and all $q_md_j$ are integers, the positive
linear form obtained by scaling this coefficient vector satisfies
$q_m(\mathcal A_m-\gamma)\to+\infty$ as $m\to\infty$.
This conclusion holds even without requiring $q_m\mathcal A_m$ to
be an integer.
\end{theorem}
\begin{proof}
Factoring $j^2-\ell^2$ in the interpolation product gives
\begin{align*}
 c^{(1)}_j&=
 \frac{2(-1)^{2m-j}j^{2m}(j+m-1)!}
 {(j-m)!(2m-j)!(j+2m)!},\\
 c^{(0)}_j&=
 \frac{2(-1)^{2m-1-j}j^{2m-2}(j+m-1)!}
 {(j-m)!(2m-1-j)!(j+2m-1)!}\qquad(j\in J_0).
\end{align*}
Adjoining the last interpolation node also gives the exact relation
\begin{equation}\label{eq:ha-d-ratio}
 d_j=c^{(0)}_j\frac{j^2+4m^2}{j^2-4m^2}\qquad(j\in J_0).
\end{equation}

Fix a prime $p$.  For each $m$, choose $j$ from $\{m,m+1\}$
with $p\nmid j$; both choices lie in $J_0$.
Legendre's formula gives, uniformly for $0\le n\le4m$,
\[
 v_p(n!)=\sum_{r\ge1}\left\lfloor\frac n{p^r}\right\rfloor
        =\frac n{p-1}+O_p(\log m).
\]
Since $v_p(j)=0$, the displayed factorial formula implies
\[
 v_p(c^{(0)}_j)
 =-\frac{2m-1}{p-1}+O_p(\log m).
\]
The numerator $j^2+4m^2$ in \eqref{eq:ha-d-ratio} is a positive
integer at most $8m^2$, so its valuation is at most
$\log_p(8m^2)$.  Its denominator can only lower the valuation.
It follows that
\[
 v_p(d_j)\le-\frac{2m}{p-1}+O_p(\log m),\qquad
 v_p(D_m)\ge\frac{2m}{p-1}-O_p(\log m).
\]
For any fixed finite set $S$ of primes we may sum these inequalities:
\[
 \liminf_{m\to\infty}\frac{\log D_m}{m}
 \ge 2\sum_{p\in S}\frac{\log p}{p-1}.
\]
The sums on the right are unbounded as $S$ increases.
For completeness, $\sum_p1/p$ diverges: otherwise the Euler products
$\prod_{p\le N}(1-1/p)^{-1}$ would be bounded, although each is at
least $\sum_{n\le N}1/n$.  Since
$\log p/(p-1)\ge(\log2)/p$, the assertion follows.
We first take the limit with $S$ fixed and only then enlarge $S$;
no uniformity in the constants $O_p(\log m)$ over a changing prime
set is needed.  This proves $\log D_m/m\to+\infty$.

Combining this result with \eqref{eq:ha-epsilon-lower} yields
\[
 \log(D_m\varepsilon_m)>
 \log D_m-m\log1536-\log(8(m-1))\longrightarrow+\infty.
\]
Finally, if every $q_md_j$ is an integer, then
$q_m=\sum_jj(q_md_j)$ is an integer, even if $q_m$ was initially
allowed to be real.  The definition of the coefficient denominator
then implies $D_m\mid q_m$, so $q_m\ge D_m$.
\end{proof}

Theorem~\ref{thm:ha-LCD} does not assert a lower bound for the
denominator of the scalar $\mathcal A_m$.  Nor does it exclude
replacing $q_md$ by a different integer vector representing the
same pair $(q_m\mathcal A_m,q_m)$, or changing the construction by
kernel corrections.  It rules out precisely the direct common-scaling
procedure for the rational vectors constructed above.
\section{Finite differences and exact denominator diagnostics}
\label{sec:harmonic-obstructions}

The following results concern particular coefficient families. They do not
exclude an unrestricted signed-weight construction.

\begin{proposition}[The coefficient annihilated by finite differences]
\label{prop:finite-difference-B}
Let $2\le r\le m$ and let
\[
 c_{m+\ell}=(-1)^\ell\binom r\ell P(\ell),\qquad 0\le\ell\le r,
\]
with all other coefficients zero. If $P\in\mathbb Q[t]$ has degree at most
$r-2$, then $B=0$. If $P$ has degree $r-1$ and leading coefficient $a$,
then $B=(-1)^r r!a$.
\end{proposition}
\begin{proof}
For $s<r$, the sum $\sum_{\ell=0}^r(-1)^\ell\binom r\ell\ell^s$
is zero; for $s=r$, it is $(-1)^rr!$. Apply these identities to
$(m+\ell)P(\ell)$.
\end{proof}

In the first case, whenever $A$ is an integer, a strictly positive error
$A-B\gamma=A$ is at least one. Thus these differences, and all their
integer linear combinations, cannot by themselves supply the required
forms. The conclusion concerns exact annihilation of $B$, independently
of any estimate for the analytic remainder.

\begin{theorem}[Primes surviving pure binomial cancellation]
\label{thm:binomial-prime-poles}
Let $2\le r\le m$, put $N=m+r$, and set
\[
 A_{m,r}=\sum_{\ell=0}^r(-1)^\ell\binom r\ell X_{m+\ell}.
\]
Every prime satisfying
\[
 \max\{m^2,N^2/2\}<p\le N^2-1
\]
has $v_p(A_{m,r})=-1$. In particular, each such prime divides the
reduced denominator of $A_{m,r}$.
\end{theorem}
\begin{proof}
We have $p>N$ and $2p>N^2$. The sums $H_j$ are therefore $p$-integral,
and the only possible term with denominator divisible by $p$ in
$H_{j^2-1}$ is $1/p$. It occurs exactly when $j^2>p$.
Let $t\in\{1,\ldots,r\}$ be the least index with $(m+t)^2>p$.
Multiplication by $p$ and reduction modulo $p$ give
\[
 pA_{m,r}\equiv-S_t\pmod p,
 \qquad
 S_t=\sum_{\ell=t}^r(m+\ell)(-1)^\ell\binom r\ell.
\]
The binomial tail identities yield
\[
 S_t=(-1)^t\binom{r-1}{t-1}
       \frac{m(r-1)+r(t-1)}{r-1}.
\]
Indeed, apply the ordinary alternating binomial tail identity and
$\ell\binom r\ell=r\binom{r-1}{\ell-1}$ separately to the two terms.
The displayed formula also holds for $t=1$.
The binomial coefficient and $r-1$ are units modulo $p$. Moreover,
\[
 0<m(r-1)+r(t-1)\le(r-1)N<rN\le N^2/2<p,
\]
where the penultimate inequality uses $r\le m$.
Thus $S_t\not\equiv0\pmod p$. Since no summand has a pole of order
greater than one, $v_p(A_{m,r})=-1$.
\end{proof}

If $r/m\to\theta\in(0,1]$, the prime number theorem and the preceding
theorem imply
\[
 \log\operatorname{den}(A_{m,r})\ge
 \left(\min\left\{2\theta+\theta^2,
                      \frac{(1+\theta)^2}{2}\right\}+o(1)\right)m^2.
\]
Here $\operatorname{den}$ denotes the positive reduced denominator.
At $r=m$ the lower bound is $(2+o(1))m^2$.
This corollary uses the prime number theorem only on intervals whose
length is a fixed positive proportion of $m^2$; it makes no claim about
primes in every interval between consecutive squares.

The short harmonic contribution nevertheless telescopes exactly:
\[
 \sum_{\ell=0}^r(-1)^\ell\binom r\ell(m+\ell)H_{m+\ell}
 =\frac{m!(r-2)!}{(m+r-1)!},\qquad r\ge2.
\]
For example, this follows from
\[
 \sum_{\ell=0}^r(-1)^\ell\binom r\ell H_{m+\ell}
 =-\int_0^1x^m(1-x)^{r-1}\,dx
\]
and the same binomial identity for the factor $\ell$.
Theorem~\ref{thm:binomial-prime-poles} shows precisely why this
telescoping does not clear the square-index harmonic denominators.

\subsection{The arithmetic cost after changing a representation}

A common denominator of one coefficient vector need not measure the
least scaling achievable after adding vectors in the kernel of the
map $c\mapsto(A,B)$. The exact lattice gives the appropriate quantity.
Choose $D>0$ with $x_j=DX_j\in\mathbb Z$, and set
\[
 z=x_{m+1}-x_m,\qquad
 h=\gcd_{m\le j\le2m}(x_j-jz)>0.
\]
The block lattice is described by
$DA-zB\equiv0\pmod h$.
For any reduced rational number $a/b$, $b>0$, the least positive integer
$Q$ for which $(Qa/b,Q)$ belongs to that lattice is therefore
\begin{equation}
 \label{eq:minimal-scalar-scaling}
 Q_{\min}=b\,\frac{h}{\gcd(h,Da-zb)}.
\end{equation}
Indeed, integrality of $Qa/b$ first forces $Q=bs$; the lattice congruence
then forces $h\mid s(Da-zb)$, which gives the formula.

For a finite diagnostic, define the rational interpolation coefficients
\[
 c_j^{(n)}=
 \frac{2(-1)^{n-j}j^{2(n-m)}(j+m-1)!}
 {(j-m)!(n-j)!(j+n)!},\qquad m\le j\le n,
\]
and put $d_j=2c_j^{(2m)}-c_j^{(2m-1)}$, interpreting the second term
as zero at $j=2m$. These are the coefficients of the upper Richardson
combination of the two adjacent reciprocal-moment interpolants.
Their rational scalar is $a_m=\sum d_jX_j$, and $\sum jd_j=1$.
Let $C_m$ be the least common denominator of the $d_j$, and let
$b_m=\operatorname{den}(a_m)$.

The following table records exact integer computations; entries are
decimal digit counts, not asymptotic estimates.
\begin{center}
\begin{tabular}{r|r|r|r}
$m$ & $C_m$ digits & $b_m$ digits & $Q_{\min}$ digits\\\hline
10 & 26 & 197 & 197\\
20 & 65 & 754 & 754\\
30 & 110 & 1667 & 1667\\
40 & 156 & 2946 & 2946\\
60 & 256 & 6476 & 6476\\
80 & 361 & 11461 & 11461
\end{tabular}
\end{center}
For every tested $m\in\{2,\ldots,20,30,40,60,80\}$, exact arithmetic
gave $C_m\mid b_m$ and $Q_{\min}=b_m$. Thus in these examples the
harmonic summation increases the denominator cost; changing the
coefficient representation cannot reduce the scalar denominator.
These finite observations do not prove an asymptotic denominator lower
bound for this Richardson family.

These computations use integer arithmetic throughout. For each block take $D=\operatorname{lcm}(1,\ldots,4m^2-1)$ and accumulate the integer partial sums $DH_n$. Compute $h,z$ from the resulting $x_j$, reduce the factorial coefficients by greatest common divisors, sum the scalar as a reduced fraction, and apply \eqref{eq:minimal-scalar-scaling}. This procedure requires no numerical evaluation of $\gamma$.

\section{Synthesis and the remaining arithmetic question}
Write $q_m(U)$ for the least multiplier in \eqref{eq:minimal-scalar-scaling}. For the upper rational approximant $U_m=\mathcal A_m$ constructed by nested interpolation above, a specific sufficient condition for \eqref{target} is
\begin{equation}\label{open}
 \liminf_{m\to\infty}q_m(U_m)(U_m-\gamma)=0.
\end{equation}
Indeed along such a subsequence write $q=q_m(U_m)$ and $\eta=q(U_m-\gamma)>0$. For fixed $k$, take $m\ge k$ large enough that $\eta<1/k^2$ and multiply the admissible pair by $\lceil k/q\rceil\le k$. This preserves support and gives $B\ge k$ and error less than $1/k$. No estimate proving \eqref{open} is available here. It concerns one prescribed sequence of slopes. Necessity for \eqref{target} has not been established.

Two arithmetic questions follow from this distinction. First, estimate the reduced denominator $b$ of $U_m$ after summing the interpolation terms. The square cutoffs make each large prime test a weighted tail sum modulo that prime. A lower bound exceeding the reciprocal of the proved lower error bound would exclude this family even with arbitrary changes of representation. An upper bound for the entire expression in \eqref{open} would yield a construction. Second, seek block weights that cancel these prime tails during the choice of the interpolant. For such a construction one needs a strict signed remainder estimate uniform for those same weights, together with an upper bound on \eqref{eq:minimal-scalar-scaling} whose product with the error vanishes. The finite-difference calculation identifies a family in which the prime tails survive.

\section{Positive polynomial integrals}
Let $\gamma$ denote Euler's constant, let $d_N=\operatorname{lcm}(1,\ldots,N)$,
and let $H_n=\sum_{j=1}^n1/j$, with $H_0=0$. For an integer polynomial $H$
of bidegree at most $(N,N)$ satisfying $H(1,1)=0$, define
\begin{equation}
 J(H)=\int_0^1\int_0^1
 \frac{H(x,y)}{(1-xy)(-\log(xy))}\,dx\,dy.
\end{equation}
The positive cone consists of nonzero polynomials of the form
\begin{equation}
 H(x,y)=\sum_{\substack{0\le a,c\le N\\(a,c)\ne(N,N)}}
 \beta_{a,c}x^a(1-x)^{N-a}y^c(1-y)^{N-c},
 \qquad \beta_{a,c}\in\mathbb Z_{\ge0}.
\end{equation}
This is the kernel of Sondow's integrals~\cite{sondow,sondowmonthly}; the
shapes are Bernstein basis polynomials without their binomial
factors~\cite{farouki}. Each admissible shape is strictly positive on the
open square and vanishes at $(1,1)$, so $J(H)>0$. Degree elevation, using
$x+(1-x)=y+(1-y)=1$, preserves nonnegative integer shape coordinates;
compare the degree-elevation property of the Bernstein
basis~\cite{farouki}.

For $H(x,y)=\sum h_{\alpha\beta}x^\alpha y^\beta$, the following
coefficient identity reduces the integral to a linear form in $\gamma$
and logarithms:
\begin{align}
 J(H)&=A(H)\gamma-B(H)+\sum_{m=2}^Np_m(H)\log m,\label{eq:form}\\
 A(H)&=\sum_{\alpha=0}^Nh_{\alpha\alpha},\qquad
 B(H)=\sum_{\alpha=0}^Nh_{\alpha\alpha}H_\alpha,\notag\\
 p_m(H)&=-\sum_{\alpha<m\le\beta}
 \frac{h_{\alpha\beta}+h_{\beta\alpha}}{\beta-\alpha}.\notag
\end{align}
For a prime $p$, put $\lambda_p(H)=\sum_{m=2}^Np_m(H)v_p(m)$.
Call $H$ \emph{log-free} when every $\lambda_p(H)$ vanishes. The formulas
imply $A(H),d_NB(H),d_N\lambda_p(H)\in\mathbb Z$. Thus a positive log-free
polynomial gives $J(H)=A(H)\gamma-B(H)>0$ with a controlled denominator.

The identity is a routine computation, analogous to Sondow's evaluation
of his integrals~\cite{sondow}. Substituting $u=xy$ and integrating out
$x$ term by term reduces $J(H)$ to
$\int_0^1\bigl(D(u)/(1-u)+C(u)/(-\log u)\bigr)\,du$, where
$D(u)=\sum_\alpha h_{\alpha\alpha}u^\alpha$ and
$C(u)=-\sum_{m=1}^N p_m u^{m-1}$, with the formula for $p_m$ extended
to $m=1$. Since $H(1,1)=0$, $D(1)=A$ and $C(1)=-A$. The identity
\eqref{eq:form} then follows from the standard evaluations
\[
 \int_0^1\Bigl(\frac1{1-u}+\frac1{\log u}\Bigr)du=\gamma,\qquad
 \int_0^1\frac{u^k-1}{1-u}\,du=-H_k,\qquad
 \int_0^1\frac{u^{m-1}-1}{-\log u}\,du=-\log m,
\]
the first of which is Sondow's $J(1-x)=\gamma$~\cite{sondowmonthly} in the
variable $u=xy$ and the last a Frullani integral.

For a single shape $t=x^a(1-x)^{N-a}y^c(1-y)^{N-c}$ the diagonal
coefficients are
$h_{\alpha\alpha}(t)=(-1)^{a+c}\binom{N-a}{\alpha-a}\binom{N-c}{\alpha-c}$,
and Vandermonde's identity gives $A(t)=(-1)^{a+c}\binom{2N-a-c}{N-a}$.
\subsection{Denominator cancellation and its exact cost}
Choose a positive divisor $q$ of $d_N$ and impose $qB(H)\in\mathbb Z$.
Writing $R=d_N/q$, this amounts to the single congruence
\begin{equation}
 c(H):=d_NB(H)\equiv0\pmod R.
\end{equation}
Let $L_N$ be the signed integer lattice of log-free polynomials of bidegree
at most $(N,N)$ satisfying $H(1,1)=0$. Here signed means that shape
coefficients may be negative; positivity is a separate constraint.

\begin{theorem}[Exact index]\label{thm:index}
For $N\ge1$, the map $H\mapsto(A(H),d_NB(H))$ from $L_N$ onto $\mathbb Z^2$
is surjective. Consequently, the sublattice
$L_N(q)=\{H\in L_N:qB(H)\in\mathbb Z\}$ has index
\begin{equation}
 [L_N:L_N(q)]=R=\frac{d_N}{q}.
\end{equation}
\end{theorem}
\begin{proof}
The log-free polynomial $1-x$ has $(A,B)=(1,0)$. For $1\le k\le N$, set
$T_k=(xy)^{k-1}(1-xy)$. Its diagonal coefficients give
$A(T_k)=0$ and $B(T_k)=H_{k-1}-H_k=-1/k$; equivalently, the change of
variables $u=xy$ gives $J(T_k)=1/k$.

The integers $d_N/k$, $1\le k\le N$, are coprime (for each prime
$p\le N$, take $k$ the largest power of $p$ not exceeding $N$), so
B\'ezout's identity gives a signed integer combination $T$ of the $T_k$ with
$(A(T),d_NB(T))=(0,1)$. Together with $1-x$, this proves surjectivity.
Reducing the second coordinate modulo $R$ gives a surjection to $\mathbb Z/R\mathbb Z$,
whose kernel has index $R$.
\end{proof}
The individual $T_k$ belong to the positive cone after degree elevation,
since $1-xy=(1-x)+x(1-y)$. Their B\'ezout combination need not be positive.
This is why surjectivity alone does not solve the approximation problem.

\begin{corollary}[Restricted supports]\label{cor:support}
Let $L_S$ be the log-free lattice on a set $S$ of shapes, with integer
basis $b_1,\ldots,b_k$. Put $c_i=d_NB(b_i)$. Then
\begin{equation}
 [L_S:L_S(q)]=\frac{R}{\gcd(R,c_1,\ldots,c_k)}.
\end{equation}
\end{corollary}
\begin{proof}
The image in $\mathbb Z/R\mathbb Z$ is generated by the residue classes of the $c_i$,
and its order is the displayed quotient.
\end{proof}
This formula detects automatic divisibility on a restricted support.

\section{A floor sum at prime powers}\label{windows}
\subsection{Statement}

Let \(M\ge 8\) run through the prime powers in increasing order, with each prime itself included. Put
\[
 d=\operatorname{lcm}(1,\ldots,M),\quad q=\lfloor\log_2 M\rfloor,\quad
 n=2\lfloor M/4\rfloor,\quad I=\{1,2,4,\ldots,n\},\quad h=1+n/2.
\]
Here \(I\) consists of 1 and every positive even index through \(n\). Let \(S=2^{\lceil\log_2(8M^2)\rceil}\), and define an integer residue \(0\le T_M<S\) by
\[
 T_M=\sum_{k\in I}\left\lfloor
 \frac{S d(-1)^k B_k}{k}\,
 \frac{q2^k+1-q}{2^{qk}}\right\rfloor \pmod S,\qquad B_1=-1/2 .
\]
\begin{theorem}\label{window} Euler's constant is irrational if and only if infinitely many prime powers satisfy
\[
                         0<T_M<S-h .
\]
\end{theorem}
Thus a rational value would eventually allow only \(h+1\) residues, namely \(0,S-1,\ldots,S-h\). The test takes an integer floor even for a negative summand. It uses no harmonic sums, numerical values of \(\gamma\), or choice of a witness prime at a given scale. The modulus uses \(O(\log M)\) bits. Computing its inputs still involves larger integers.

\begin{proof}

Write \(s=2^{q-1}\), \(t=2^q\) and \(H_a=\sum_{i=1}^a1/i\). The integer \(A=d(qH_{s-1}+(1-q)H_{t-1})\) clears both harmonic sums. If \(x_k\) denotes the expression inside the floor divided by \(S\), the digamma expansion gives
\[
 |d\gamma-A-\textstyle\sum x_k|\le
 E_M=\frac{4(2q-1)d\,n!}{6.28^{\,n+1}s^n}.
\]
Indeed at each site \(m\) the harmonic sum plus the Bernoulli terms through degree \(n\) approximates \(\gamma+\log m\), and the two logarithms cancel. The first omitted term bounds the positive-real digamma remainder by \(|B_{n+2}|/((n+2)m^{n+2})\). The even Bernoulli size formula, \(\zeta(n+2)<2\), and \(n+1<2\pi s^2\) give the displayed loose rational bound. See \cite{DLMF}.

Since \(s>M/4\), \(n=M/2+O(1)\), and the prime number theorem gives \(\log d=M+o(M)\), Stirling's formula gives
\[
 \limsup_{M\to\infty} M^{-1}\log E_M
 \le \tfrac12(1-\log(3.14))< -0.07 .
\]
In particular \(SE_M<1\) eventually. Write \(W=\sum\lfloor Sx_k\rfloor\) before reducing modulo \(S\). Then
\[
 S d\gamma=S A+ W + u+v,\qquad 0\le u<h,\quad |v|\le SE_M<1.
\]
If \(d\gamma\) is an integer, the integer \(u+v\) lies strictly between \(-1\) and \(h+1\), hence in \(\{0,\ldots,h\}\). This proves the exceptional-residue implication whenever \(SE_M<1\), including at finite indices. If \(\gamma\) is rational, its denominator eventually divides \(d\).

Conversely, suppose all sufficiently large prime powers yield exceptional residues. We can write \(W=Sz-a\) with \(0\le a\le h\). It follows that there is an integer \(Z_M=A+z\) with \(|d_M\gamma-Z_M|\le(h+1)/S\). For consecutive prime powers \(M<N\), the lcm ratio \(r=d_N/d_M\) is the base prime of \(N\), so \(r\le N<2M\) by Bertrand's postulate. Therefore
\[
 |Z_N-rZ_M|\le (h_N+1)/S_N+r(h_M+1)/S_M<1
\]
eventually, since \(h_M=M/4+O(1)\), \(S_M\ge8M^2\). This integer vanishes. The fractions \(Z_M/d_M\) stabilize and their limit is \(\gamma\).

\end{proof}
\subsection{Sharpness of the natural distance scale}

Write \(\|y\|\) for distance to the nearest integer. On this same prime-power sequence,
\[
 \inf_{x\notin\mathbb Q}\limsup_M M\|d_Mx\|=1 ,
\]
and the infimum is attained. This explains why a small interval of order \(1/M\) arises in the proof.

\textbf{Lower bound.} If the limsup were strictly below one, then for some \(c<1\) the nearest integers \(Z_M\) would satisfy \(|d_Mx-Z_M|\le c/M\) eventually. The prime number theorem gives \(N/M\to1\) for consecutive prime powers, since even the next prime has that property. Hence \(|Z_N-rZ_M|\le c/N+rc/M<1\) eventually. Stabilization gives \(x\in\mathbb Q\).

\textbf{Attainment.} Set \(x=\sum_{p\ge5,\ p\ {\rm prime}}1/d_p\). At index \(M\), all terms through \(M\) become integers after multiplication by \(d_M\). If \(p\) is the next prime, each successive prime supplies at least another factor \(p\) to the lcm. The positive normalized tail is at most \(\sum_{i\ge1}p^{-i}=1/(p-1)\). It tends to zero and is always nonzero, whereas a rational \(x\) would make \(d_Mx\) integral eventually. Thus \(x\) is irrational and its limsup is at most one since \(p-1\ge M\). The lower bound gives equality.

\section{How the constructions fit together}
The polynomial integral, prime-power floor sum and harmonic block retain different information about an integer linear form. For the integral, positivity of the polynomial ensures nonvanishing, and cancellation of the prime logarithms gives a rational part of controlled denominator. The index theorem measures exactly the extra restriction when that denominator is reduced. At degree $46$ the earlier project computations on positive shapes gave $0<d_{23}J(H)<7.71\cdot10^{-8}$~\cite{collected}. This is a finite certificate. A proof by this route still requires certificates at unbounded orders with multipliers eventually divisible by each fixed integer.

In the signed Stirling construction of~\cite{collected}, a positive quadratic form bounds the size of the error, while a marked coefficient sum modulo three detects nonvanishing. On selected smooth supports the dimension spanned by small admissible completions is at least $r-O(M^{0.99})$, where $M$ is the scale and $r$ the number of marked pairs. This dimension estimate does not force a short completion outside the residue kernel: even a full-rank sublattice can have trivial image modulo three. These results explain why the signed construction requires a residue estimate on the very vectors for which the norm is small.

A related Binet construction in the project uses dilations $2$ and $3$ to cancel logarithms on sites up to $3M$, with $M$ a power of two. It produces mass-one rational approximants below $\gamma$ with error bounded by a polynomial in $M$ times $\exp(-\eta M)$ for a constant $\eta>3$~\cite{dilation}. Here the open quantity is the reduced denominator at the selected rational value. In contrast, the nested block construction proves a lower bound on the cost of keeping a prescribed coefficient vector. Neither bound transfers between the two families.

The floor-sum criterion has a different output: all entries are integers by construction. Its proof converts the eventual confinement of residues to a small set into exact stabilization of successive rational approximants. Testing that confinement at finitely many prime powers cannot decide whether it persists. Together these constructions separate three obligations that occur in different guises throughout the project: arithmetic admissibility, strict nonvanishing and an estimate at the scale of the final integer form.

\section{Conclusion}
The arithmetic projection onto $B$ is surjective on every sufficiently large block. The full two-coordinate image is explicitly computable on every block. The analytic construction achieves the desired direction and exponential decay with rational weights, while the valuation estimates quantify the failure of common scaling. The unresolved step is to obtain vanishing positive error at the arithmetic scale of an attainable integral pair. For unrestricted signed block weights, Corollary~\ref{equiv} identifies the exact logical strength of that step.
\section*{Acknowledgements}
The author used Claude (Anthropic) and Codex (OpenAI) to explore proof strategies and check mathematical arguments. Claude reviewed the asymptotic estimates for the two-dilation construction and identified a correction to the stated convergence rate. Codex helped derive the harmonic-block lattice and interpolation results, wrote and ran exact-arithmetic checks, and drafted and edited the manuscript.

\end{document}